\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=28mm,bottom=27mm,headheight=15pt]{geometry}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,microtype,booktabs,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true]{hyperref}
\definecolor{ink}{HTML}{242424}
\definecolor{graytext}{HTML}{494949}
\hypersetup{pdftitle={A seven-sixths bound for flags of seven-polytopes},
pdfauthor={Mack Grenfell},linkcolor=ink,citecolor=ink,urlcolor=ink}
\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathcal F}
\newcommand{\sect}[2]{\par\addvspace{11pt}\noindent\if\relax\detokenize{#1}\relax\else{\large\bfseries\color{ink}#1\quad}\fi{\large\bfseries #2}\par\nobreak\smallskip\noindent\ignorespaces}
\newcommand{\tagline}[1]{\par\addvspace{7pt}\noindent\textbf{#1}\quad\ignorespaces}
\newcommand{\titleline}[2]{\noindent{\color{ink}\small\scshape #1}\par\vspace{5pt}\noindent{\LARGE\bfseries #2}\par\vspace{10pt}\noindent\ignorespaces}
\newcommand{\stopproof}{\hfill$\square$}
\fancypagestyle{opening}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\begin{document}\color{ink}
\thispagestyle{opening}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{18.5}{23}\selectfont\bfseries A seven-sixths bound for flags of seven-polytopes\par}
\vspace{9pt}
{\color{graytext}Mack Grenfell\hfill Version 1.2.0\quad 30 December 2026\par}
\vspace{12pt}
\small\textbf{Abstract.}
We bound the number of complete flags of any convex seven-polytope with $N$ nonempty faces by $O(N^{7/6})$. We use four-step walks in the face lattice to count incidences away from a partitioning hypersurface. On the hypersurface, tangent hyperplanes identify groups of incidences that descend to dimension six. A count in four-dimensional sections controls their total contribution.\par
\endgroup
\medskip\noindent
A complete flag of a $d$-polytope $P$ contains one face of each dimension $0,\ldots,d-1$ in a chain. Write $\F(P)$ for the number of such flags, $N(P)$ for the number of nonempty faces including $P$, and $f_{ij}$ for the number of incidences between faces of dimensions $i<j$. B\'ar\'any asked if $\F=O_d(N)$ for fixed $d$ \cite[Problem~20]{K}. In dimension seven this holds for polytopes with simple facets \cite{S}. The general linear bound remains open. We improve the exponent $4/3$ in \cite[Theorem~4]{G}.

\tagline{Theorem.} For every real convex seven-polytope $P$,
\[
             {f_{23}=O(N^{7/6})}
             \qquad\text{and}\qquad {\F=O(N^{7/6})}.
\]
Here $N=N(P)$ and the implied constants are absolute.

\sect{1}{Plan of the proof}
Write $B$ for a polygon, $T$ for a three-face and $I=f_{23}$. We count pairs $B<T$.

\medskip
\noindent\begin{tabular}{@{}p{.21\linewidth}p{.745\linewidth}@{}}
\toprule
\textbf{Step} & \textbf{What the step controls}\\
\midrule
Walks, \S2 & Four-step paths between face spans have at most four decodings once the last step escapes a specified space.\\[4pt]
Partition, \S3 & Except for $O(N^{7/6})$ pairs, the planes of the polygons in each $T$ pass through one projective point.\\[4pt]
Projection, \S4 & Each retained group gives a six-polytope with at most $N$ faces. The sum of the numbers of selected edges and polygons in these polytopes is $O(N)$.\\[4pt]
Sections, \S5 & In a single group with $M$ selected edges and polygons, the incidence count $j$ satisfies $j^5\le C_0 M^6$.\\[4pt]
Summation, \S6 & The six-dimensional theorem gives $j\le C_6 N$. Multiplying first, then summing sixth roots, costs $O(N^{7/6})$.\\
\bottomrule
\end{tabular}

\sect{}{From incidences to flags}
For an edge $e$ of $P$ the face figure $P/e$ has dimension five. Theorems~1 and 3 of \cite{G} give $\F(P/e)\le432 f_2(P/e)\le1728 f_1(P/e)$. Each flag through $e$ also chooses one of its two endpoints. Summing and using $f_1(T)\le3f_2(T)$ by planarity gives
\[
 I\le\F(P)=2\sum_e\F(P/e)\le3456 f_{13}\le10368 I.
\]
The first inequality holds because every incident pair extends to a flag and no flag contains two different pairs of these ranks.

\newpage
\titleline{02\quad /\quad Consecutive ranks}{Four steps through face spans}
Embed a polytope at height one. The cone $C$ over it is pointed, and each face $X$ has a homogeneous span $L_X$ of dimension $\dim X+1$, called its rank. By exposedness $C\cap L_X$ is exactly the cone face over $X$. Thus spans identify faces and detect inclusion. Here we suppress $L$ when writing sums and intersections of spans.

\tagline{Lemma 1.} Select $m$ faces of rank $r-1$ and $n$ faces of rank $r$ of the same polytope, for consecutive nonempty proper ranks. Select any $i$ incidences between them. Then
\[
 i\le 16(m+n)\qquad\text{or}\qquad i^4\le4096 m^2 n^3.
 \tag{1}
\]
Polarity gives the version with the roles of $m,n$ interchanged.

\tagline{Two consequences of convexity.}
Among the rank-$r$ neighbors of a fixed rank-$(r-1)$ face $B$, at most two lie in a prescribed $(r+1)$-space through $B$. Also, among the facets of a fixed rank-$r$ face $T$, at most two contain a prescribed $(r-2)$-space in their spans. Both tests apply to linear spaces that need not be face spans.

Indeed, for three distinct same-rank faces choose one relative interior vector in each cone face and one nonnegative exposing form for each. The evaluation matrix has zero diagonal and positive off-diagonal entries, hence positive determinant. In the first test all the forms kill $B$, so the vectors are independent modulo $B$. In the second the restricted forms on $T$ are independent, so their common kernel has codimension three.

\tagline{Counting paths.}
Assume $i>16(m+n)$ and put $a=i/(4m)$, $b=i/(4n)$. Repeatedly delete vertices of the incidence graph of current degree below $a$ on the lower side or below $b$ on the upper side. At most $ma+nb=i/2$ edges disappear. Count paths in what remains of the form
\[
   T_0\ \supset\ B_1\ \subset\ T_1\ \supset\ B_2\ \subset\ T_2
   \qquad (T_1\ne T_0,\ B_2\ne B_1,\ T_2\not\subset T_0+T_1).
\]
The space $T_0+T_1$ has dimension $r+1$ as $T_0\cap T_1=B_1$. It contains $B_2$, so the first test excludes at most two last steps. This gives at least
\[
 (i/2)(a-1)(b-1)(a-2)\ge i^4/(1024m^2n)
\]
paths. Since $T_1=B_1+B_2$, the sum $T_0+T_2$ contains $T_1$. The last escape adds one dimension, so $T_0+T_2$ has dimension $r+2$. Consequently $T_0\cap T_2=B_1\cap B_2$ by inclusion and dimensions. The second test gives at most two possibilities for each of $B_1,B_2$ from the endpoints, and their sum fixes $T_1$. There are at most $4n^2$ paths. This proves (1).\stopproof

\medskip\noindent
The same argument works with any minimum degree $d>4$ on both sides. In \S5 we keep the factor four but count only the endpoint pairs that can actually occur.

\newpage
\titleline{03\quad /\quad Polynomial partition}{One projective point for each three-face}
Let $V$ be the eight-dimensional homogeneous space. Choose a linear map $u:V\to\R^4$ invertible on every $L_T$. Each restriction requires a single determinant to be nonzero. Their product is a nonzero polynomial, since a basis of any one $L_T$ can be extended to a basis of $V$. Write $s_T:\R^4\to L_T$ for the inverse.

Choose $h\in V^*$ so the points $p_T=h\circ s_T$ in $(\R^4)^*$ are distinct. Indeed the maps $s_T$ have different images, and each equality $h\circ s_T=h\circ s_{T'}$ excludes a proper subspace of choices for $h$. For $B<T$, $s_T$ on $u(L_B)$ is fixed by $B$. Thus all $p_T$ with $T>B$ lie on the affine line $\ell_B$ of extensions of $h\circ(u|_{L_B})^{-1}$ from $u(L_B)$. Its direction annihilates $u(L_B)$. We index lines by $B$ and count only the original incidences, so coincident lines and extra incidences cause no difficulty.

\sect{}{Off the partitioning hypersurface}
Put $D=\lceil N^{1/6}\rceil$. Polynomial partitioning \cite[Theorem~2.3]{HS} gives a nonzero polynomial $f$ of degree at most $D$ with at most $AN/D^4$ points in each component of $\{f\ne0\}$. Section~7 gives the construction with $A=64^4$. A line that meets the complement meets at most $D+1$ components by univariate root counting.

In each occupied component let $n_i$ count its points and $m_i$ the polygon labels incident with them. Thus $\sum m_i\le(D+1)N$ and $\sum n_i\le N$. By (1) and Cauchy--Schwarz the cost off the hypersurface is at most
\begin{align*}
 16(D+2)N+8\sum_i m_i^{1/2}n_i^{3/4}
 &\le 16(D+2)N+8\sqrt{(D+1)N}\sqrt{N\sqrt{AN/D^4}}\\
 &=O(N^{7/6}).
\end{align*}

\sect{}{On the hypersurface, including singular points}
At a zero $p$ of $f$, let $s(p)$ be the least order of a partial derivative nonzero at $p$. Choose a derivative of order $s(p)-1$ with nonzero gradient $y_p\in\R^4$ there. On each line $\ell$ let $t(\ell)$ be the least order with a derivative not identically zero on $\ell$, allowing order zero. At an incidence on the hypersurface, $s(p)\ge t(\ell)$. Strict inequality costs at most $D$ points per line by restricting one witnessing derivative. At equality the chosen derivative vanishes along the line, so its tangent hyperplane contains the line.

Put $z_T=\R s_T(y_{p_T})$ at these zeros, and take any line in $L_T$ at other points. Call $B<T$ good if $z_T\subset L_B$. At equality the direction of $\ell_B$ kills $y_{p_T}$, so $y_{p_T}\in u(L_B)$ and the pair is good. The total number $b$ of bad occurrences is therefore $O(N^{7/6})$.

\newpage
\titleline{04\quad /\quad Recovery and projection}{Grouping without counting a face too often}
Fix a three-face $T$ with $b_T$ bad facets. We need to recover $z_T$ from a polygon $B$ without knowing which $T$ contains it. Keep a good facet $B$ if it has at most 600 sides and two distinct sides whose spans contain $z_T$.

\sect{}{Recovering the line}
Two distinct side spans in $L_B$ are planes in a three-space, so they meet in exactly one line. Thus a retained polygon has at most $\binom{600}{2}=179700$ possible lines. We count discarded facets next.

Consider a good polygon with at most one side span containing $z_T$. Choose a vertex $v$ outside that side, or any vertex if there is no such side. The two sides at $v$ lead to different neighboring facets of $T$. Both neighbors are bad. Indeed, the span of a shared edge is the intersection of the two facet spans, so a good neighbor would put $z_T$ in the edge span.

Let $m_v$ be the number of bad facets through $v$. In the cyclic order at $v$, every assigned polygon lies between two distinct bad entries. There are at most $m_v$ such polygons if $m_v\ge2$ and none otherwise. The number assigned is thus at most $2(m_v-1)_+$.

\sect{}{Counting marked corners}
In the dual three-polytope mark the $b_T$ vertices for bad facets. Inside each dual facet connect its marked vertices by a noncrossing tree, with open arcs in the interior. A pair occurs at most twice. If two vertices belong to two different facets, they are the endpoints of the common edge. Removing duplicate arcs leaves a simple planar graph, so
\[
        \sum_v(m_v-1)_+\le 6b_T .
\]
This bounds the assigned polygons by $12b_T$, including triangles. The sum of all facet lengths in $T$ is at most six times the facet count by planarity. Discarding long polygons and the bad occurrences as well, the total loss over all $T$ satisfies $L\le15b+I/100$. Group the remaining pairs by $z=z_T$. Each three-face occurs in at most one group.

\sect{}{Projecting along $z$}
In a nonempty group project $C$ to $V/z$. The sum of nonnegative forms exposing one witnessing pair of edges is zero on $C$ precisely on $C\cap z$. It descends to a strictly positive form off the origin in the image cone. The latter is finitely generated and spans the quotient, so a section at value one is a six-polytope $Q$. Every nonzero cone face of the image lifts by pulling back its supporting form to a distinct nonzero face of $C$. Hence $N(Q)\le N$.

If $z\subset L_X$, an exposing form for $X$ kills $z$. Its descended form shows that the image cone face has full inverse image in $C$ exactly the cone on $X$. Its dimension drops by one. Thus retained pairs become distinct edge--polygon pairs of $Q$. This works at a collapsed vertex ray or at a projective point at infinity.

\newpage
\titleline{05\quad /\quad Sections}{A bound when most polygon sides are selected}
Consider each $T$ with at least one retained incidence. A side of its projected polygon $Y$ lifts fully to a face in $T$ of cone dimension three or two, since the kernel has dimension one. The first case gives a good facet. In the second, the lifted edge is incident to two bad facets. A good one would project onto the same side, contradicting the full lift. The number of these extra sides is at most $3b_T$ by planar adjacency on the bad facets. Write $q_T$ for the original facet count and $k_T$ for the retained count. Keep the projected polygon only if $4k_T\ge3(q_T+3b_T)$. It then has at least three quarters of its sides selected. Otherwise $k_T\le3(q_T-k_T)+9b_T$. Summing over discarded polygons, with $J$ incidences left, gives
\[
 I\le J+4L+9b\le J+I/25+69b. \tag{2}
\]

\tagline{Lemma 2.} In a six-polytope select $n$ polygons, and on each select at least three quarters of its sides. For $m$ distinct selected edges and $j$ selected incidences, put $M=m+n$. Then $j^5\le 4\,784\,128 M^6$.

\tagline{Proof.}
Assume $j>16M$ as the other case is immediate. Peel both sides at $d=j/(4M)>4$. At most $Md=j/4$ incidences disappear. Call the surviving polygons large. For upper bounds we use their \emph{original} selections. Each large polygon has at least $d$ originally selected sides. Write $X,Y$ for polygon spans of rank three, $a,c$ for edge spans of rank two.

\tagline{A section estimate.} For any family of large polygons lying in a five-space $W$, let $U$ be the union of their selected edges. Then $d$ times the family size is at most $12|U|$. Indeed slice $Q$ by the height-one flat of $W$. This section has dimension at most four and contains those polygons and edges as faces by restriction of exposing forms. Each polygon of length $l$ contributes at least $l/2\ge d/2$ consecutive pairs of selected sides. At each vertex of the section, mark the vertices of its figure corresponding to edges in $U$. Consecutive selected pairs give distinct edges between marks, since the two sides span the polygon. These graphs are planar, so the total is at most $6|U|$ as each marked edge has two ends. A section of dimension two has at most one polygon and satisfies the same estimate directly.

\tagline{Counting intersecting spans.} Let $K_0$ count ordered large pairs $X,Y$ meeting in a one-space. Each gives at least $d/2$ selected sides $a$ of $X$ disjoint in span from $Y$, by the second test in \S2. Fix $a$. Each such $Y$ determines a unique five-space $W=a+Y$ containing $X=a+(X\cap Y)$. Let $h_W$ count the large $Y$ disjoint from $a$ giving $W$, and $k_W$ count large $X$ in $W$ selected at $a$. Spaces with $k_W\le2$ contribute at most $2n$ to $\sum_W k_W h_W$.

Here the sum ranges over spaces with $h_W>0$, so $\sum_W h_W\le n$. For the spaces with $k_W\ge3$, let $U_W$ be the selected edge union of the $h_W$ polygons. For $c\in U_W$ the space $a+c$ has dimension four. At most two of the $k_W$ polygons lie in it by the first test in \S2. Every other $X$ fixes $W=X+c$ because $X+c$ then strictly contains $a+c$ and lies in $W$. Therefore for each fixed $c$, summing over $W$ with $k_W\ge3$ and $c\in U_W$ costs
\[
             \sum_W k_W\le3\sum_W(k_W-2)\le3r_a,
\]
where $r_a$ is the original selected degree of $a$.

\newpage
\titleline{06\quad /\quad Summation}{The bound and the remaining gap}
Use $dh_W\le12|U_W|$ and sum first over the at most $m$ choices of $c$. Thus for fixed $a$ the contribution from $k_W\ge3$ is at most $36mr_a/d$. Summing also over $a$, using $\sum_a r_a=j$, gives
\[
 K_0 d/2\le 2mn+36mj/d\le146M^2.
\]
At least $j/2$ incidences survive peeling and each continuation allows at least $d/2$ choices. Hence the peeled graph supplies at least $(j/2)(d/2)^3$ escaping paths of \S2. The endpoints have rank three and meet in dimension one, so there are at most $4K_0$ paths. Thus $jd^4\le64\cdot292M^2$. Substituting $d=j/(4M)$ proves Lemma~2.\stopproof

\sect{}{Proof of the theorem}
For each group $z$ let $j_z$ count its remaining incidences, and $M_z$ its distinct selected edges plus its selected polygons. The recovery bound in \S4 gives $\sum_z M_z\le179701N$. Each pair in a group can be extended to a complete flag of its six-polytope $Q_z$, and no flag serves two different pairs. By \cite[Theorem~2]{G} we have $j_z\le C_6 N(Q_z)\le C_6 N$ with $C_6=10^{17}$. Multiply this by Lemma~2 to obtain
\[
 j_z^6\le 4\,784\,128 C_6 N M_z^6,\qquad
 J=\sum_z j_z\le (4\,784\,128 C_6 N)^{1/6}\sum_z M_z.
\]
Together with (2) and the bound on $b$ this gives the theorem.\stopproof

\tagline{What remains.}
The proof still pays a superlinear cost on the polynomial partition and within the projected groups. In particular, a bound for each $N(Q_z)$ separately gives no linear bound for their sum. Many other faces of $P$ can survive in several projections. A strategy for a linear bound has to account for this reuse and for configurations with no large groups.

\sect{}{What Lean checks}
The \href{https://github.com/macklpgr/seven-sixths-flags/tree/v1.2.0/lean}{formal proof} starts with a finite convex hull of affine dimension seven in a finite-dimensional real normed space. The ambient dimension may be larger. The declaration \texttt{Seven.convexSevenOfFive} gives
\[
                 f_{23}^6\le K N^7\qquad\text{and}\qquad \F^6\le K N^7,
\]
where $K$ is \texttt{Seven.boundConstant} evaluated at $64^4$. The proof uses $f_2\le4f_1$ for five-polytopes twice, on the edge figures in \S1 and in the six-dimensional bound with $C_6=10^{17}$. Version~1.1.0 assumed the polygon inequality. The imported proof of \cite[Theorem~3]{G} now supplies it.

The code proves the partition estimate from Borsuk--Ulam, using the Tau Ceti contributors' Lean proof of that theorem \cite{TC}. It constructs the projection, counts its sides and proves Lemma~2 for arbitrary selections meeting the stated density condition. In particular, it does not assume the existence of a family of groups satisfying the estimates in this section.

\newpage
\titleline{07\quad /\quad Polynomial partition}{Four bisections at a time}
Here is the version of the Guth--Katz construction \cite[\S4]{GK} used in the formal proof. Given $n$ points in four-space and an integer $D\ge1$, we want a nonzero polynomial of degree at most $D$ leaving at most $64^4 n/D^4$ points in any one component of its complement.

\tagline{A simultaneous cut.}
For an integer $d\ge1$, take the tensor products of the univariate interpolation polynomials for $d$ distinct real nodes in each coordinate. These $d^4$ polynomials have degree at most $4(d-1)$ and are independent by evaluation on the grid. Let $f_a$ be their linear combination with coefficient vector $a$ on the unit sphere.

For each of fewer than $d^4$ finite sets $S$, take the lower median $m_S(a)$ of $f_a$ on $S$, with value zero for the empty set. It is continuous, since for nonempty $S$ it is the maximum, over strict majorities of $S$, of the minimum on that majority. The map with coordinates $m_S(a)-m_S(-a)$ is continuous and odd. By Borsuk--Ulam it has a zero. At this vector neither strict sign can hold on a majority of any $S$. The polynomial is nonzero and has degree at most $4d$.

\tagline{Keeping track of the degree.}
Start with the constant one. At scale $k=1,2,4,\ldots$ we have at most $k^4$ sign classes, each containing at most $n/k^4$ points, and the product so far has degree at most $32(k-1)$. Bisect all current classes simultaneously four times, always setting $d=2k$. Before the last cut there are at most $8k^4<(2k)^4$ classes. Ignore zeros when forming the two children of a class. Each new factor costs at most $8k$ degrees, so the product at scale $2k$ has degree at most $32(2k-1)$.

Take the largest dyadic $k$ with $32(k-1)\le D$. Then $D<64k$, which gives the desired bound. Every factor has constant sign on a connected component off the product's zero set. One can also work directly with sign classes, since a segment joining two different classes meets the zero set.

\sect{}{Authorship and review}
\small
OpenAI Codex, directed by Mack Grenfell, developed the mathematics, wrote the paper and ran the checks. Three other Codex agents reviewed the original argument. Codex checked the revised reduction and incorporated the formal proof from \cite{G}. No person has checked the proofs. This preprint has not been peer reviewed.

\begingroup
\renewcommand{\refname}{References}

\endgroup
\end{document}